\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array,tabularx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,backgrounds,shapes.geometric}
\usepackage{needspace}
\usepackage{cite}
\usepackage[backref=page]{hyperref}
\definecolor{linkblue}{RGB}{0,72,186}
\definecolor{ink}{RGB}{40,40,40}
\definecolor{tealblue}{RGB}{0,110,140}
\definecolor{rust}{RGB}{180,80,30}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Reading OpenAI's Proof of the abc Conjecture: Arithmetic Tensor Geometry and the Interplay of Addition and Multiplication},pdfauthor={Tokuhiro Eto}}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\crefformat{section}{#2\S#1#3}\crefformat{subsection}{#2\S#1#3}
\crefrangeformat{section}{#3\S\S#1#4--#5#2#6}\crefrangeformat{subsection}{#3\S\S#1#4--#5#2#6}
\crefmultiformat{section}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefmultiformat{subsection}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefformat{equation}{#2(#1)#3}
\Crefformat{section}{#2\S#1#3}\Crefformat{subsection}{#2\S#1#3}\Crefformat{equation}{#2(#1)#3}
\Crefrangeformat{section}{#3\S\S#1#4--#5#2#6}\Crefrangeformat{subsection}{#3\S\S#1#4--#5#2#6}
\Crefmultiformat{subsection}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\Crefmultiformat{section}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\renewcommand*{\backrefalt}[4]{\ifcase #1 \or\ (Cited on p.~#2.)\else\ (Cited on pp.~#2.)\fi}
\setlist{itemsep=1pt,topsep=3pt}
\setlist[itemize]{label={\color{ink!55}\textendash},leftmargin=1.3em}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{.6\baselineskip plus .2\baselineskip}{-.5em}{\normalfont\itshape}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}

\newcommand{\HH}{\mathsf H}
\newcommand{\eg}{\mathbf e}

\newcommand{\leanb}[1]{\texttt{\hyphenchar\font=-1\relax #1}}

\begin{document}
\sloppy
\title[Reading OpenAI's proof of the $abc$ conjecture]{Reading OpenAI's Proof of the \texorpdfstring{$abc$}{abc} Conjecture\\[4pt] {\normalfont\large Arithmetic Tensor Geometry and the Interplay of Addition and Multiplication}}
\author{Tokuhiro Eto}
\address{Universit\'{e} Claude Bernard Lyon 1, CNRS, Centrale Lyon,
 INSA Lyon, Universit\'{e} Jean Monnet, ICJ UMR5208,
 69622 Villeurbanne, France}
\email{eto@math.univ-lyon1.fr}

\begin{abstract}
In December 2026 OpenAI released a proof of the $abc$ conjecture with a Lean formalization, written in the same framework, arithmetic tensor geometry (ATG), as its proof of the extended Riemann hypothesis (ERH). We explain the direct proof of the classical conjecture over the integers from the viewpoint of ATG. Its model is the Mason--Stothers theorem. Multiplication enters as divisibility of a single auxiliary polynomial in Witt coordinates; a second grading lets this polynomial have high degree in the three directions $X$, $Y$, $X+Y$ at once. Addition enters only as a congruence of jets. We give an explicit low-degree example, not in the OpenAI paper, that already exceeds the one-third barrier of ordinary polynomials. In this proof ATG combines savings obtained from different objects at different places: in characteristic zero, recording the position of a target among tensor factors costs a bounded amount, while in characteristic $p$ a decoder detects that position at a logarithmic profit. The two OpenAI proofs use the same adelic comparison theorem, and their formalizations share its ingredients as code ($306$ declarations of the ERH library are used by the abc proof); the arithmetic input is entirely different. Our earlier reading of such proofs through divisibility, amplification and cost control applies only in part, and we isolate four mechanisms beyond it. We also report our own rebuild of the formal proof and its re-checking by Lean's kernel and an independent kernel.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The $abc$ conjecture asks how much multiplicative structure an additive relation can carry. If $a+b=c$ with coprime positive integers, can the primes dividing $abc$, counted once each, be much smaller than $c$? Masser and Oesterl\'e conjectured that $c\le K_\varepsilon\operatorname{rad}(abc)^{1+\varepsilon}$ for every $\varepsilon>0$ \cite{Masser1985,Oesterle1988}. In our view its interest lies less in its many consequences than in what it says: an additive relation places a strong constraint on the multiplicative structure of the integers it involves.

In December 2026 OpenAI released a proof \cite{OAI-ABC}, with a Lean formalization \cite{OAI-LEAN}. The same release contained a proof of the extended Riemann hypothesis (ERH) for Dedekind zeta functions \cite{OAI-ERH}, written in the same framework, \emph{arithmetic tensor geometry} (ATG) \cite{OAI-EUC,OAI-ATG,OAI-ADL}, which we explained in \cite{EtoERH}. This paper is a sequel to \cite{EtoERH}. On 7 December Alp\"oge had announced proofs of $abc$ and related results obtained with Claude, releasing Lean statements without proofs \cite{AlpogeAnn,AlpogeStatements}; the OpenAI paper states that its work was conducted independently and makes no claims of priority \cite[\S1.5]{OAI-ABC}. Our question is:
\begin{quote}
\emph{Why can the same arithmetic tensor geometry that controls the distribution of primes also control the interplay between addition and multiplication in the integers?}
\end{quote}

\subsection*{Scope}
The OpenAI paper proves more than the classical conjecture: an explicit constant $K_\varepsilon$ through an effective truncated Vojta inequality \cite{OAI-VOJTA}, an algorithm for the least constant, $abc$ over number fields, and height inequalities on curves. We treat only the \emph{direct proof} of the classical statement over $\Z$ (\S\S2--12 and \S13.1 of \cite{OAI-ABC}), which the paper presents as a complete proof not using \cite{OAI-VOJTA}. We checked this in the Lean development: the import closure of the formal proof of classical $abc$ contains no module of the effective or Vojta developments (\cref{sec:formalization}). The dependence runs the other way: the Vojta route uses a lemma of the direct proof. We do not discuss inter-universal Teichm\"uller theory \cite{Mochizuki2021,ScholzeStix2018}, and we do not reconstruct the proof in full.

\subsection*{The proof in brief}
The model is the Mason--Stothers theorem for polynomials. Its proof attaches \emph{one} auxiliary object, the Wronskian $f'g-fg'$, to all three terms of $f+g=h$, and retains the excess multiplicity of every root (\cref{sec:abc}). Over $\Z$ the OpenAI proof proceeds in four steps.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Local saving.} For each exceptional triple ($R\le(1-\eta)H$, where $H=\log c$ and $R=\log\operatorname{rad}(abc)$) it builds three integral matrices $S_1,S_2,S_3$ (\emph{probes}), one per term, depending on a large scale parameter $T$. Their norms, minimized \emph{separately at each place}, have adelic sum $\le-\frac\eta4TH$: half of the excess multiplicity is saved at the primes, and the size at infinity is charged to the smallest term.
\item \emph{Coupling by jets.} One polynomial matrix $G$ over $\F_p$ makes the three products $GS_\ell$ agree to high order at the triples, encoded as integer points. Multiplication enters as divisibility in Witt coordinates, where a second grading, \emph{energy}, allows vanishing in the three directions $X$, $Y$, $X+Y$ at once. Addition enters only as a congruence of jets.
\item \emph{An upper bound in characteristic $0$.} The coupling is compiled into linear maps and placed on four points of the plane. ATG bounds the cost of recording the position of a chosen target among $m$ tensor factors by a constant independent of $m$. This uses the saving, a placewise form of the product formula, the wide separation of the heights of the triples, and a step, found by pigeonhole among many triples, at which one more triple changes the relevant functional very little.
\item \emph{A lower bound in characteristic $p$.} A decoder built from $G$ \emph{detects} that position. This turns hidden information into a direct sum worth $w\log m$, where $w$ is a mean width, at the cost of a test whose price, a chord, is shorter; the net gain, a positive multiple of $\log m$, exceeds the constant for large $m$.
\end{enumerate}
The contradiction shows that no long list of exceptional triples with widely separated heights exists. So there are finitely many exceptions, and $K_\varepsilon$ exists, but this argument gives no value for it (\cref{subsec:final}).

\subsection*{Main points}
\emph{Where addition meets multiplication.} In the direct proof the two operations meet in a single auxiliary polynomial on two Witt variables. It must be divisible in three coordinate systems at once (\cref{prop:aux}). Ordinary polynomials cannot do this beyond one third of their degree. In Witt coordinates the paper reaches one half asymptotically, and an $e$th power factor then yields about $\frac{e-1}2$ copies per unit of degree; the copy lost at $e=1$ is the radical (\cref{sec:jets}).

\emph{An explicit example.} We give an explicit Witt-coordinate polynomial of weighted degree $7$ over $\F_3$, not in the OpenAI paper, whose directional degree is $3$ in all three directions. Its ratio $\frac37$ already exceeds the one-third barrier (\cref{ex:three}). It can be checked by hand.

\emph{What is shared with ERH.} The two proofs use one theorem as a black box, the adelic comparison theorem for tensors, with its calculus, and both prove joint convexity of the placement. The formalizations share the ingredients of this layer as code. The import closure of the formal abc proof has $507$ modules, of which $243$ also lie in that of ERH: $45$ in the ERH \texttt{Price} library, the rest mostly general utilities. Following the constants actually used by the three abc theorems gives $306$ declarations in $38$ of these $45$ modules. Several further steps are analogous, and the arithmetic is problem-specific (\cref{sec:comparison,sec:formalization}). In our reading, ATG acts in these two proofs as a \emph{ledger} that prices information, not as a source of arithmetic: a problem enters through a profile of local savings and a certificate of nondegeneracy.

\emph{Beyond divisibility, amplification and cost control.} Our earlier reading of such proofs through these three principles \cite{Eto2026v1,EtoERH} applies only in part. The product formula is not applied to any single probe, and amplification is informational (a $\log m$ gain from the position of a target). Four mechanisms lie outside that scheme: selection by a pigeonhole on increments, detection of a hidden index, change of characteristic with rank-measured errors, and coupling by jets. The first and last have no analogue in ERH. Unlike ERH, the certificate of nondegeneracy is built from the hypothetical counterexamples themselves.

\subsection*{What we did and did not do}
We read \S\S1--13.1 of \cite{OAI-ABC} and the cited parts of \cite{OAI-ADL,OAI-EUC}. We rederived the saving inequality and the bookkeeping of \S\S11--12, verified every numerical example and several constants by computer, and recorded what we could not verify. We analyzed the Lean development statically (statements, import closure, correspondence with the paper, comparison with the ERH formalization), and then rebuilt it and checked it on our own machine (\cref{sec:formalization}). We did not check that the Lean proof follows the paper step by step, nor every lemma of \S\S5--8 of \cite{OAI-ABC}. Citations of \cite{OAI-ABC} use its printed numbering and always carry the reference, so that, for instance, \cite[Thm.~2.1]{OAI-ABC} is not our \cref{thm:ms}. All mathematics described here is due to the authors of the respective works, except \cref{ex:three}, which we found while writing (\cref{subsec:three}) and for which we have not searched the literature; we make no claims of priority.
\section{The \texorpdfstring{$abc$}{abc} conjecture: addition and multiplication}\label{sec:abc}

\subsection{One triple}
Consider
\[
 3+125=128,\qquad\text{that is,}\qquad 3+5^3=2^7 .
\]
The \emph{radical} keeps the primes that occur and forgets their exponents:
\[
 \operatorname{rad}(3\cdot125\cdot128)=2\cdot3\cdot5=30,
\]
although $3\cdot125\cdot128=48000$. The sum $c=128$ is larger than $\operatorname{rad}(abc)=30$, and its \emph{quality}
\[
 q(a,b,c)=\frac{\log c}{\log\operatorname{rad}(abc)}=\frac{\log128}{\log30}\approx1.427
\]
exceeds $1$. A single integer can be made as large as one likes without new prime factors: just raise the exponents. The $abc$ conjecture says that this freedom is severely restricted once three coprime numbers are tied by an addition.

\subsection{Height and radical}
For coprime positive integers $a+b=c$ put
\[
 H=\log c,\qquad R=\log\operatorname{rad}(abc),\qquad q=H/R ,
\]
where $\operatorname{rad}(m)=\prod_{p\mid m}p$. The height $H$ measures the size of the numbers in the additive relation; $R$ records only \emph{which} primes occur. The gap
\[
 H-R=\sum_{x\in\{a,b,c\}}\ \sum_{p\mid x}\bigl(\operatorname{ord}_p(x)-1\bigr)\log p\;-\;\log(ab)
\]
is the excess multiplicity of the three numbers minus the sizes of $a$ and $b$. The conjecture of Masser and Oesterl\'e \cite{Masser1985,Oesterle1988} says that for every $\varepsilon>0$ there is $K_\varepsilon$ with
\begin{equation}\label{eq:abc}
 c\le K_\varepsilon\operatorname{rad}(abc)^{1+\varepsilon}.
\end{equation}
Triples of quality greater than $1$ exist in abundance, and $q$ is not bounded by $1$ (\cref{tab:triples}). For $j\ge1$, one has $2^{j+2}\mid 3^{2^j}-1$, so $1+(3^{2^j}-1)=3^{2^j}$ has $c/\operatorname{rad}(abc)\ge2^{j+1}/3$ \cite[\S1]{OAI-ABC}. What the conjecture asserts is that for each \emph{fixed} $\varepsilon>0$ only finitely many triples have $q\ge1+\varepsilon$.

Precisely, for $\varepsilon>0$ put $\eta=\varepsilon/(1+\varepsilon)$ and call a triple \emph{exceptional} if $R\le(1-\eta)H$, that is, $c\ge\operatorname{rad}(abc)^{1+\varepsilon}$, or $q\ge1+\varepsilon$. Then \eqref{eq:abc} holds for every $\varepsilon>0$ if and only if for every $\varepsilon>0$ there are only finitely many exceptional triples. One direction absorbs the finitely many exceptions into $K_\varepsilon$. For the other, apply \eqref{eq:abc} with $\varepsilon/2$: on the exceptions this bounds $\operatorname{rad}(abc)$ and then $c$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
triple & $\operatorname{rad}(abc)$ & $H$ & $R$ & $q=H/R$ & $\tfrac12(R-\log b)$ \\
\midrule
$1+8=9$ & $6$ & $2.197$ & $1.792$ & $1.226$ & $-0.144$\\
$5+27=32$ & $30$ & $3.466$ & $3.401$ & $1.019$ & $+0.053$\\
$3+125=128$ & $30$ & $4.852$ & $3.401$ & $1.427$ & $-0.714$\\
$1+4374=4375$ & $210$ & $8.384$ & $5.347$ & $1.568$ & $-1.518$\\
$2+3^{10}\cdot109=23^5$ & $15042$ & $15.677$ & $9.619$ & $1.630$ & $-3.029$\\
\bottomrule
\end{tabular}
\caption{Small triples (values computed by us). The last column is the heuristic balance \eqref{eq:heuristic}, with $a\le b$; it is negative exactly when $\operatorname{rad}(abc)<b$. The last triple is due to Reyssat.}\label{tab:triples}
\end{table}

\paragraph{Why it matters.} Three consequences show the reach of the classical statement over $\Z$. \emph{Fermat for large exponents}: if $x^n+y^n=z^n$ with coprime positive integers, then $z^n\le K_\varepsilon(xyz)^{1+\varepsilon}<K_\varepsilon z^{3+3\varepsilon}$, so $n$ is bounded in terms of $K_\varepsilon$; with an explicit $K_\varepsilon$ the bound is explicit. \emph{Fermat--Catalan}: only finitely many triples $(x^p,y^q,z^r)$ of coprime positive powers with $\frac1p+\frac1q+\frac1r<1$ satisfy $x^p+y^q=z^r$, all exponents together, since then $\frac1p+\frac1q+\frac1r\le\frac{41}{42}$. (Triples, not solutions: $1^p+2^3=3^2$ for every $p$.) \emph{Elliptic curves}: for the Frey--Hellegouarch curve $y^2=x(x-a)(x+b)$, whose discriminant is $16(abc)^2$, the conjecture bounds the discriminant by a power of the conductor; over $\Q$, abc is equivalent to a modified form of Szpiro's conjecture \cite{Oesterle1988}. Deeper consequences, such as Elkies' deduction of Mordell's conjecture \cite{Elkies1991}, need $abc$ over number fields, which we do not discuss.

\subsection{The polynomial model}\label{subsec:ms}
For polynomials the conjecture is a theorem, and its proof is the model for everything below. Let $f+g=h$ in $\C[t]$ be coprime and not all constant, and let $n_0$ be the number of distinct roots of $fgh$.

\begin{theorem}[Mason--Stothers \cite{Stothers1981,Mason1984}]\label{thm:ms}
$\max(\deg f,\deg g,\deg h)\le n_0-1$.
\end{theorem}
\begin{proof}[Proof {\cite[\S I.3]{Oesterle1988}}]
Put $W=f'g-fg'$. It is nonzero because $f/g$ is not constant, and $f'h-fh'=W=h'g-hg'$ because $h=f+g$. A root $\alpha$ of multiplicity $m$ of $fgh$ is a root of exactly one of $f,g,h$. Computing $W$ with that polynomial shows $\operatorname{ord}_\alpha W\ge m-1$. Summing over roots, $\deg W\ge\deg(fgh)-n_0$. Since $\deg W\le\deg f+\deg g-1$, this gives $\deg h\le n_0-1$. The other pairs give the rest.
\end{proof}

Three features matter. \emph{One} auxiliary object $W$ serves all three terms, since it can be computed from any pair. It \emph{retains the excess multiplicity} $m-1$ at every root, whichever term the root belongs to, and loses exactly one copy per root; that lost copy is the radical. Its \emph{degree} is controlled by a pair of terms. Over $\Z$ none of this is directly available. The construction of the Wronskian by ordinary differentiation cannot be used directly over the integers, and divisibility of an integer would bound its size only from below; a matching upper bound has to come from elsewhere. What can survive is the bookkeeping.

\subsection{The bookkeeping over \texorpdfstring{$\Z$}{Z}}\label{subsec:heuristic}
The outline of \cite[\S1.6]{OAI-ABC} begins with a thought experiment. Let $a\le b$. Suppose that for a large even $T$ there were a nonzero integer $\mathcal N$ with three ``expressions'', one for each $x\in\{a,b,c\}$. The expression for $a$ would give $T^{-1}\log|\mathcal N|\le\frac12(H+\log a)$, and the expression for $x$ would exhibit divisibility by $(x/\operatorname{rad}x)^{T/2}$. By coprimality every prime of $abc$ divides just one entry, so the $p$-adic bounds add up:
\begin{equation}\label{eq:heuristic}
 \frac1T\sum_v\log|\mathcal N|_v\le\frac{H+\log a}2-\frac{\log a+\log b+\log c-R}2=\frac{R-\log b}2=\frac{R-H}2+O(1).
\end{equation}
Here $v$ runs over the primes and the archimedean place, and the $O(1)$ is $\frac12(H-\log b)\in[0,\frac12\log2]$, since $b\ge c/2$. The size at infinity is charged to the smallest term. Its $\frac12\log a$ cancels the $\frac12\log a$ in the total excess $\frac12(\log abc-R)$, even when $a=1$. For an exceptional triple of large height the right side is at most $-\frac12\eta H+O(1)<0$, which contradicts the product formula $\sum_v\log|\mathcal N|_v=0$.

In our reading this is the Mason--Stothers count with every term halved (\cref{tab:ms}). The paper itself claims only that its argument ``likewise seeks to retain the excess multiplicities from all three terms at once'' \cite[\S1.4]{OAI-ABC}. No such integer exists; the proof replaces it in two parts.

\emph{Three objects instead of one.} For each triple the paper constructs three integral matrices, the \emph{probes} $S_1,S_2,S_3$ for $a,b,c$. For the \emph{placewise minimum} it realizes \eqref{eq:heuristic} up to an arbitrarily small multiple of $H$ (\cref{sec:jets}):
\begin{equation}\label{eq:saving}
 \frac1T\sum_v n_v\min_{\ell}\log\|S_\ell\|_v\le-\frac\eta4\,H .
\end{equation}
Here $\|\cdot\|_v$ is the largest absolute value of an entry at the place $v$, and $n_v$ are the local weights; they are all $1$ over $\Q$, and the paper works over $\Q(i)$, where the normalized sums are unchanged. Each probe separately satisfies $\sum_vn_v\log\|S_\ell\|_v\ge0$ by the product formula applied to a nonzero entry.

\emph{A coupling instead of an identity.} To contradict \eqref{eq:saving} one must know that the three probes ``express the same number''. Addition enters here, as a congruence of jets that couples the probes (\cref{sec:jets}), and arithmetic tensor geometry then replaces the product formula (\cref{sec:atg}). \Cref{tab:triples} also shows why the argument is asymptotic: for $5+27=32$ the $O(1)$ term wins and \eqref{eq:heuristic} is positive.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Mason--Stothers & direct proof of $abc$\\
\midrule
root of multiplicity $m$ & prime power $p^e$ dividing one entry\\
excess $m-1$ retained by $W$ & about $\frac{e-1}2$ per unit of degree retained by the auxiliary polynomial $f_*$, hence by the probes\\
one Wronskian for all three terms & three probes coupled by one certificate $G$\\
identity $f+g=h$ & congruence of jets at the encoded triples\\
$\deg W\le\deg f+\deg g-1$ & size at $\infty$ charged to the smallest entry (clause (i) of \cref{prop:aux})\\
zeros of $W\le\deg W$ (as $W\ne0$) & adelic tensor comparison (\cref{sec:atg,sec:proof})\\
\bottomrule
\end{tabularx}
\caption{A functional comparison, not an equivalence of constructions.}\label{tab:ms}
\end{table}
\section{Arithmetic tensor geometry revisited}\label{sec:atg}

\subsection{What ATG must do here}\label{subsec:why}
Before any definition, the role of ATG in this proof can be stated in one line: \emph{it combines arithmetic savings obtained from different objects at different places.} In four steps:
\begin{enumerate}[label=(\arabic*)]
\item \emph{One object.} For a nonzero rational number $\mathcal N$, the product formula $\sum_v\log|\mathcal N|_v=0$ compares local information at all places, because the same $\mathcal N$ is measured everywhere.
\item \emph{The obstacle.} The proof has three probes instead of one number, and only \eqref{eq:saving} holds: the sum of placewise \emph{minima} is negative. On its own this is worthless. The numbers $1$ and $p^k$ each satisfy the product formula, yet their placewise minima are $p^{-k}$ at $p$ and $1$ elsewhere, with logarithmic sum $-k\log p$. A negative sum of minima can contradict something only if the objects are tied together; the coupling of \cref{sec:jets} ties the probes, and ATG turns that tie into an inequality.
\item \emph{The upper bound.} The adelic comparison theorem (\cref{thm:adelic}) gives a product inequality for tensors. From it the paper derives a \emph{placewise choice} principle (\cref{prop:menu}), which turns the savings of different probes at different places into a bound for one geometric functional $\HH$. After the probes have been compiled into tensors (\cref{subsec:compile}), and together with a quiet step chosen among many triples and the separation of their heights, this yields $\HH(X_m)-m\HH(U)\le L_c$ (\cref{subsec:upper}): recording which of $m$ positions holds a distinguished factor costs at most a constant, independent of $m$. (The sans-serif $\HH$ is the functional of \cref{thm:adelic}, not the height $H=\log c$.)
\item \emph{Detection.} In characteristic $p$ a decoder built from the coupling detects that position at a profit of order $\log m$, namely $(w-|AT|)\log m$ up to errors, for a mean width $w$ and a ``wire'' $|AT|$ (\cref{subsec:lower}). For large $m$ this contradicts the uniform upper bound of step (3), which was derived from the arithmetic saving.
\end{enumerate}
We now recall only what these steps use; motivation and examples are in \cite[\S\S4--5]{EtoERH}. The abc paper cites the adelic comparison theorem of \cite{OAI-ADL} and the Euclidean geometry of \cite{OAI-EUC}. It does not cite the paper \emph{Arithmetic tensor geometry} \cite{OAI-ATG}, nor the ERH paper.

\subsection{Placed tensors, stacks and direct sums}
A \emph{placed tensor} is an array whose indices (\emph{legs}) are assigned to points of an auxiliary plane. A \emph{tensor restriction} applies one linear map at each point; legs at the same point can be mixed, legs at different points cannot. For a finite set $S$ of points let $W(S)$ be half the perimeter of its convex hull (for a segment, its length), the planar mean-width diversity of Bryant and Tupper \cite{BryantTupper2014}.

Information can be recorded in a placed tensor in two ways. Take $m=3$ tensors $C\otimes U\otimes U$, $U\otimes C\otimes U$, $U\otimes U\otimes C$, which differ in the \emph{position} of the factor $C$. Their \emph{stack at $M$} (the paper's term) records the position only at one point $M$; at every other point the three blocks share their coordinates. Their \emph{direct sum on $S$} gives each block its own coordinates at \emph{every} point of $S$, so the position is known everywhere. The direct sum of $q$ unit scalars is the \emph{shared label} $D_S(q)=\sum_{j\le q}\bigotimes_{x\in S}u_j$.
Shared information has a price, the mean width (\cref{fig:stack}). The paper warns that ``the distinction will matter when we test for the position of a probe'' \cite[\S9.1]{OAI-ABC}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 pt/.style={circle,fill=ink,inner sep=1.6pt},
 lab/.style={font=\footnotesize,align=center}]
 \begin{scope}
 \coordinate (A) at (0,0); \coordinate (L) at (1.3,1.1); \coordinate (M) at (2.6,1.1); \coordinate (T) at (5.2,0);
 \fill[tealblue!8] (A)--(L)--(M)--(T)--cycle;
 \draw[tealblue,thick] (A)--(L)--(M)--(T)--cycle;
 \draw[rust,thick,dashed] (A)--(T);
 \foreach \p in {A,L,M,T} \node[pt] at (\p) {};
 \node[below left] at (A) {$A$}; \node[above] at (L) {$L$}; \node[above] at (M) {$M$}; \node[below right] at (T) {$T$};
 \node[lab,anchor=north] at (0,-0.35) {input\\ packets};
 \node[lab,anchor=north] at (5.2,-0.35) {probe row,\\ decoder};
 \node[lab,anchor=south] at (1.0,1.45) {transport\\ columns};
 \node[lab,anchor=south] at (2.9,1.45) {transport rows,\\ \textbf{position}};
 \node[rust,font=\footnotesize] at (2.6,-0.3) {test wire $|AT|$};
 \node[tealblue,font=\footnotesize] at (2.3,0.45) {$w=W(\{A,L,M,T\})$};
 \end{scope}
 \node[lab,anchor=west,text width=6.6cm,align=left] at (6.9,0.55) {%
 \textbf{stack at $M$:} $C\!\otimes\! U\!\otimes\! U$, $U\!\otimes\! C\!\otimes\! U$, $U\!\otimes\! U\!\otimes\! C$, with the position known at $M$ only.\\[4pt]
 \textbf{decoder test:} a wire $A\to T$ carries a guess $j$; ideally the decoder keeps only the block whose position is $j$.\\[4pt]
 \textbf{direct sum:} the position is then known at $A,L,M,T$.\\[6pt]
 $\underbrace{w\log m}_{\text{shared position}}-\underbrace{|AT|\log m}_{\text{test wire}}=\eg\log m>0$};
\end{tikzpicture}
\caption{The four points of \cite[\S11]{OAI-ABC}, with the vertical scale greatly exaggerated (in the paper $L,M$ sit at a tiny height $t$, and the width excess $\eg=w-|AT|$ is of order $t^2$). The gain is positive because the path $A\,L\,M\,T$ is longer than the segment $AT$. Copying the position to $L$ and controlling the errors cost only part of $\eg\log m$ (\cref{subsec:lower}).}\label{fig:stack}
\end{figure}

\subsection{The comparison theorem}
Let $K$ be a number field. A \emph{place} $v$ of $K$ is an absolute value extending the usual one on $\Q$, $p$-adic or archimedean; $K$ is \emph{totally imaginary} if it has no real embedding. The weights are $n_v=[K_v:\Q_{v_0}]/[K:\Q]$, and $F_v$ is the maximum entry norm at finite places and the Euclidean norm at infinite ones. Put $\operatorname{soft}_w(a_j)=w\log\sum_je^{a_j/w}$, so that $q$ equal arguments $a$ give $a+w\log q$.

\begin{theorem}[{\cite[Thm.~9.1]{OAI-ABC}, i.e.\ \cite[Thm.~A.1(1)--(3)]{OAI-ADL}}]\label{thm:adelic}
For every totally imaginary number field $K$ there is a geometric tensor functional $\HH$ over $K$ such that for every $\theta>0$ there are probability distributions of tensor functionals $P_v$ over $K_v$, one at each place $v$, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $\HH$ is invariant under nonzero scalars, additive on $\otimes$, nonincreasing under tensor restrictions, and combines a direct sum on $S$ by $\operatorname{soft}_{W(S)}$.
\item Each $P_v$ is additive on $\otimes$, gives $\theta\log|a|_v$ to a scalar $a$, is nonincreasing under restrictions of operator norm $\le1$, and combines direct sums by $\operatorname{soft}_{W(S)}$ (by $\operatorname{soft}_{W(S)+\theta/2}$ at infinity).
\item For each nonzero placed tensor $X$ over $K$,
\begin{equation}\label{eq:pf}
 P_v(X)\le \HH(X)+\theta\log F_v(X),\qquad \sum_vn_v\bigl(\mathbb E P_v(X)-\HH(X)\bigr)\ge0 .
\end{equation}
\end{enumerate}
\end{theorem}

For a scalar, \eqref{eq:pf} is the product formula. The rules in (i) and (ii) are logarithmic versions of those of Strassen's asymptotic spectrum of tensors \cite{Strassen1988}. For a tensor, $\HH$ is a ``soft logarithmic rank'' whose temperature is the spread of the legs. A wire $I_q$ between points $a,b$ has value $|ab|\log q$, a shared label has value $W(S)\log q$, and for every sum
\begin{equation}\label{eq:soft}
 \mathcal P\Bigl(\sum_{j\in J}X_j\Bigr)\le\max_j\mathcal P(X_j)+W(S)\log|J|\qquad(\mathcal P=\HH\text{ or a finite-place }P_v).
\end{equation}
Moving a leg of dimension $q$ a distance $\delta$ costs at most $\delta\log q$. A direct sum of $m$ equal tensors on $S$ costs exactly $W(S)\log m$ more than one of them. A stack is not free in general. In the proof, its cost is controlled only by the combination of the arithmetic saving, placewise choice, and the choice of a quiet step (\cref{subsec:upper}). The ERH proof uses a version of \cref{thm:adelic} over $\overline\Q$ with suprema at the finite places \cite[Thm.~4.2]{OAI-ERH}. Here one field suffices, $K=\Q(i)$, so the hypothesis ``totally imaginary'' costs nothing: it is a standing convention of \cite{OAI-ADL} (``we can always adjoin $i$'').

\subsection{Two new tools}\label{subsec:newtools}
The ERH proof applies its comparison theorem to one tensor at a time. The abc proof must also handle a tensor that is decomposed \emph{differently at each place}, which is exactly the situation of \eqref{eq:saving}.

\begin{proposition}[{Placewise choice \cite[Prop.~9.3]{OAI-ABC}}]\label{prop:menu}
Let $X\neq0$ be a tensor over $K$ on points of width $w>0$. At each place choose $X=E_v+Y_v$, $E_v\ne0$, from a finite list of decompositions. Suppose that for some $\sigma>0$ and $h>2\log2/\sigma$
\[
 \sum_vn_v\log F_v(E_v)\le-\sigma h,\qquad \max\Bigl\{\sum_vn_v\log^+F_v(E_v),\ \sum_vn_v\log^+F_v(Y_v)\Bigr\}\le10h .
\]
Then, with $\alpha=\sigma/(2(\sigma+20))$,
\begin{equation}\label{eq:menu}
 \HH(X)\le\max_v\HH(Y_v)+w\log\frac3{2^\alpha-1}.
\end{equation}
\end{proposition}
In words: if the parts $E_v$ save height in total, then the \emph{other} parts $Y_v$ must carry the value of $X$, up to a loss that depends neither on the field nor on the number of choices. The proof expands $(E_v+Y_v)^{\otimes m}$. Terms with few factors $Y_v$ keep the saving in norm; if every $Y_v$ had small value, the remaining terms would lower $\HH$ by a fixed amount per factor. For large $m$ both are excluded by a height estimate for the single tensor $X$, which the paper derives from \eqref{eq:pf} \cite[Lemma~9.2]{OAI-ABC}. In \cite{OAI-ADL} the logic runs the other way: the analogous Lemma~A.6 is proved first, and the product inequality is deduced from it.

\begin{proposition}[{Residue fields \cite[Prop.~9.4]{OAI-ABC}}]\label{prop:residue}
Fix $K$ and a finite list of nonzero placed tensors over $K$. Let $p\to\infty$ along any sequence of chosen unramified places $v\mid p$ with residue field $\F_p$. Fix $W_0,D_0>0$. For tensors over $\F_p$ on point sets of width at most $W_0$ with at most $p^{D_0}$ entries, there are functions $\HH_p$ such that, with errors $o(1)$ as $p\to\infty$:
\begin{enumerate}[label=(\roman*)]
\item $\HH_p(\overline X)=\HH(X)+o(1)$ for each listed $X$, where $\overline X$ is the reduction at $v$;
\item $\HH_p$ obeys the rules of $\HH$ (products, restrictions, direct sums, the sum bound \eqref{eq:soft}, and the wire rule with rank over $\F_p$) up to $o(1)$, for any fixed finite number of operations.
\end{enumerate}
\end{proposition}
Part (i) holds only for the fixed list. The rules in (ii), including the sum bound \eqref{eq:soft}, hold for arbitrary tensors within the format bounds, but only for a fixed finite number of operations; this is why $m_*$ is fixed before $p\to\infty$ (\cref{subsec:lower}). The proof is a summability argument. By the second inequality in \eqref{eq:pf}, the total expected gap $\sum_vn_v(\HH(X)+\theta\log F_v(X)-\mathbb EP_v(X))$ is at most $\theta$ times a height, so the gaps tend to zero along the places, and one functional per large $p$ does the job. Taking $\theta$ large makes the value on an integral lift independent of the lift, which defines $\HH_p$ on arbitrary residue tensors. The ERH proof used a different residue functional $J$, exact but only one-sided, $J(\overline T)\le\HH(T)$ \cite[Lemma~4.3]{OAI-ERH}. In abc the bridge carries a characteristic-zero upper bound to the residue field, where the lower bound is computed with the rules of $\HH_p$. The Lean development formalizes a one-sided interface (\texttt{Cost.Recovery}), which suggests that the argument consumes only one direction; we have not checked this in detail.
\section{From arithmetic jets to a finite obstruction}\label{sec:jets}

This section explains how a list of exceptional triples produces the probes of \eqref{eq:saving} together with a polynomial identity that couples them. The result is the input to the \emph{finite obstruction} theorem (\cref{thm:obstruction}), whose proof occupies \cref{sec:proof}.

\subsection{Witt coordinates and the energy grading}
Fix a prime $p$ and a length $s\ge2$, and put $P=p^{s-1}$. The ring $\Z/p^s\Z$ is identified with the ring $W_s(\F_p)$ of $p$-typical Witt vectors of length $s$: a residue $x$ becomes a vector of \emph{slots} $(x_0,\dots,x_{s-1})\in\F_p^s$, and ring operations are given by universal integer polynomials in the slots \cite{Witt1937}. For $s=2$, $p=3$ the map is $x\mapsto(x\bmod3,\ (x-x^3)/3\bmod3)$, and the second slot of a sum is
\[
 (z+\Delta)_1=z_1+\Delta_1-z_0^2\Delta_0-z_0\Delta_0^2 ,
\]
so even the slot of weight $p$ has terms of weight one in the increment (we checked that this map is a ring isomorphism $\Z/9\to W_2(\F_3)$). A polynomial ``in Witt variables'' is an ordinary polynomial in the slots over $\F_p$. Two gradings are used \cite[\S2]{OAI-ABC}:
\[
 \text{weight of slot }j=p^j,\qquad \text{energy of slot }j=j\,p^j .
\]
Jets are taken in the weight: the \emph{jet through weight $D$} of $g$ at $z$ is $g(z+\Delta)$ (Witt addition) modulo monomials in $\Delta$ of weight $>D$. The energy is invisible in the base slot. Its role is to control the higher slots under substitution: replacing Witt variables by ring polynomials of degree $\le\kappa$ multiplies degree bounds by $\kappa$ but preserves energy bounds \cite[Lemma~2.2]{OAI-ABC}.

\subsection{Vanishing in three directions at once}\label{subsec:three}
The entries of $A+B=C$ are the values of the linear forms $X_1$, $X_2$, $X_1+X_2$. The analogue of $W=f'g-fg'$ must be divisible, simultaneously, by high powers of whichever form carries the multiplicity. Over an ordinary polynomial ring this is impossible at the required strength. Call the \emph{$X$-degree} of a monomial its degree in the first variable of a coordinate system $(X,Y)$. If every monomial of $f$ has $X$-degree at least $t$ in each of the systems with first variable $X_1$, $X_2$, $X_1+X_2$, then $X_1^{t}X_2^{t}(X_1+X_2)^{t}\mid f$, so a nonzero $f$ has degree at least $3t$. The \emph{one-third barrier} follows: the minimum directional degree is at most a third of the degree. In Witt coordinates the $X$-degree is the \emph{weighted} degree in all slots of $X$, so a higher slot such as $X_1$ contributes $p$ to the $X$-degree without being a $p$th power of $X_0$. Ordinary and Witt polynomials are compared below only through these directional-degree conditions, each in its own coordinates.

\begin{example}[An explicit example beyond the one-third barrier]\label{ex:three}
Let $p=3$, $s=2$, and write $X=(X_0,X_1)$, $Y=(Y_0,Y_1)$, where the slots have weights $1$ and $3$. Over $\F_3$ put
\[
 F=X_0^3Y_0^3(X_0+Y_0)+(X_0-Y_0)(X_0^3Y_1-X_1Y_0^3).
\]
\emph{Weight and two directions.} Expanded, $F=X_0^4Y_0^3+X_0^3Y_0^4+X_0^4Y_1-X_0^3Y_0Y_1-X_0X_1Y_0^3+X_1Y_0^4$. Every monomial has weight $7$, $X$-degree at least $3$ and $Y$-degree at least $3$. For instance, $X_0^4Y_1$ has $Y$-degree $3$ through the single slot $Y_1$.

\emph{The third direction.} Put $S=X+Y$ (Witt addition), so that $X=S-Y$ with $(S-Y)_0=S_0-Y_0$ and $(S-Y)_1=S_1-Y_1+S_0^2Y_0-S_0Y_0^2$ over $\F_3$. Substituting gives
\[
 F(S-Y,Y)=S_0^3Y_0^3(S_0-Y_0)+(S_0+Y_0)(S_0^3Y_1-S_1Y_0^3),
\]
whose six monomials $S_0^4Y_0^3$, $S_0^3Y_0^4$, $S_0^4Y_1$, $S_0^3Y_0Y_1$, $S_0S_1Y_0^3$, $S_1Y_0^4$ all have $S$-degree at least $3$. The carry terms $S_0^2Y_0-S_0Y_0^2$ of $(S-Y)_1$ are essential: with the carry-free substitution $(S-Y)_1=S_1-Y_1$, one monomial, $-S_0Y_0^6$, of $S$-degree $1$ would survive, and the carry contributes $+S_0Y_0^6-S_0^3Y_0^4$, which removes it. (The identity is $F(S-Y,Y)=-F(S,-Y)$; negation is slotwise for odd $p$.)

\emph{Nonvanishing.} $F\big((1,0),(1,0)\big)=1\cdot1\cdot2=2\neq0$ in $\F_3$.

So $F$ has minimum directional degree $3$ in weight $7$. An ordinary polynomial of degree $7$ has minimum directional degree at most $\lfloor7/3\rfloor=2$, and degree $3$ in all three directions would require degree at least $9$.
\end{example}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lc@{}}
\toprule
construction & minimum directional degree / total degree\\
\midrule
ordinary polynomials (barrier) & $\le\frac13$\\
\cref{ex:three} (and its powers), $W_2(\F_3)$ & $\frac37$\\
asymptotic construction of \cite[Prop.~3.1]{OAI-ABC} & $\frac12-\epsilon$\\
\bottomrule
\end{tabular}
\caption{Directional degree in three directions. Degrees are weighted in the Witt rows.}\label{tab:third}
\end{table}

\paragraph{How the example was found.} For each weight $D$ we listed the monomials of weight $D$ in $X_0,X_1,Y_0,Y_1$ with $X$- and $Y$-degree at least $t$. We rewrote each in the coordinates $(S,Y)$ with the Witt subtraction polynomials, and imposed the linear conditions that all monomials of $S$-degree below $t$ vanish. The kernel was computed by exact rank computation over $\F_3$. Weight $7$ is the smallest weight at which a nonzero solution with $t/D>\frac13$ appears, and there the solution is unique up to a scalar. We checked the result with independent code.

\paragraph{What the example shows, and what it does not.} The example is not in \cite{OAI-ABC}. We obtained it in the course of this analysis, and we make no claim of novelty with respect to the literature on Witt vectors, which we have not searched. It is a small instance of clause (i) of \cref{prop:aux} below, the directional-degree condition, with ratio $\frac37$ instead of $\frac12-\epsilon$. It does not illustrate clause (ii) (divisibility after substituting a power), the stability of that divisibility on jets, or nonvanishing at a general target. No energy bound is needed to verify this example; that is a statement about $F$, not about length-two Witt vectors in general. The approach to $\frac12$ in the paper needs large $s$ and the energy bound.

\begin{proposition}[{\cite[Prop.~3.1]{OAI-ABC}, abridged}]\label{prop:aux}
Fix $0<\epsilon<1/100$ (a small parameter, distinct from the $\varepsilon$ of \eqref{eq:abc}) and a bound on the number of coordinate systems. For every large $s$ and $T_0\ge s^6$, with $\rho=\epsilon/(400s)$, there are $Z_{\rm bad}$ and $p_0$ such that for $p>p_0$ and any finite list of points of $W_s^2$ (with $X_2$ a unit and the bases of $X_1/X_2$ distinct), after excluding at most $Z_{\rm bad}$ points (the excluded set may depend on $p$ and the list), every remaining point is a \emph{target}: for every multiple $T$ of $T_0$ there is a polynomial $f_*(X_1,X_2)$ of degree $\le D=TP$, nonzero at the target, such that in each of the systems $(X_1,X_2)$, $(X_2,X_1)$, $(X_1+X_2,X_2)$:
\begin{enumerate}[label=(\roman*)]
\item every monomial has $X$-degree at least $(\frac12-\epsilon)D$;
\item writing $X=G^eZ'+\Delta$ (here $G$ is a Witt variable standing for a factor, not the certificate of \cref{subsec:probes}), every coefficient through weight $\rho D$ in $\Delta$ is divisible by the base slot $G_0$ to order at least $\bigl(\frac{e-1}2-2\epsilon e\bigr)D$.
\end{enumerate}
\end{proposition}

The two clauses are the two halves of \eqref{eq:heuristic}. Clause (i) will give the archimedean bound $\frac12(H+\log a)$: half the degree sits in the direction of the smallest entry. Clause (ii) gives the divisibility, $\frac{e-1}2$ copies of $G$ per unit of degree whenever $G^e$ divides an entry. The source of $(e-1)/2$ is a \emph{disparity between degree and energy}. Substituting $X=G^e$ multiplies the directional degree by $e$, but the energy bound is unchanged; a dimension count (with a fourth-moment concentration estimate in the energy simplex) shows that after substitution the $G$-degree of a typical monomial is about $e\cdot\frac D2$, while the higher slots of $G$ carry only about $\frac D2$. So the base slot $G_0$ must carry about $(e-1)\frac D2$; the few exceptional monomials are removed by linear conditions \cite[Lemma~3.2]{OAI-ABC}. Thus ``$-1$'' is the share of the higher slots and ``$/2$'' is the directional half; for $e=1$ nothing is gained, which is the radical. Divisibility persists on jets by a translation lemma (Lemma~3.3 there), and the nonvanishing at a target follows from a zero estimate in the base slots that excludes at most $Z_{\rm bad}$ points, independently of $p$ (Lemma~3.4 there). With three coordinate systems it suffices to take $s\ge2^{\lceil10^6/\epsilon\rceil}$; this is one source of the tower-type constants.

\subsection{From triples to probes}\label{subsec:probes}
Let $\epsilon=\eta/1000$ and $E=\lceil3/\epsilon\rceil$. For an exceptional triple, written $(A_1,A_2,A_3)=(A,B,C)$ with $A\le B$ (capitals as in the paper) \cite[\S4]{OAI-ABC}:
\begin{enumerate}[label=(\alph*)]
\item \emph{Factor} $A_\ell=\prod_{e=1}^EG_{\ell e}^{\,e}$ by dividing each prime exponent by $E$ with remainder; then $R\le\sum_{\ell,e}\log G_{\ell e}\le R+3H/E$. (For $3+125=128$ and $E=3$: $G_A=(3,1,1)$, $G_B=(1,1,5)$, $G_C=(2,1,4)$, and $\log30\le\log120\le\log30+H$.)
\item \emph{Encode} each $G_{\ell e}$ in base $\lceil \exp(H/k)\rceil$, where $k$ is a large integer fixed in advance (the \emph{digit parameter}), and collect base and digits in an integer vector $z\in\Z^f$ with $\|z\|_\infty\le\exp(2H/k)$. On a sublist with the same digit counts (pigeonhole over $(k+1)^{3E}$ patterns) there are polynomials $a_\ell=\prod_eg_{\ell e}^e$ in the same variables with $a_\ell(z_i)=A_\ell$ at every label $i$ (the index of a triple in the sublist).
\item \emph{Substitute}: $\Phi=f_*(a_1,a_2)$, computed with Witt ring operations. Clause (ii) for the systems with first variable $X_1$, $X_2$ makes $\Phi$ divisible by $g_{\ell e}(Z_0)^{P b_e}$, $b_e\approx T\frac{e-1}2$, for $\ell=1,2$. The third entry needs care: $a_3\ne a_1+a_2$ as polynomials; \emph{the addition law holds only at the points $z_i$}. The paper Taylor-expands $f_*$ in the third system in the Witt increment $\Delta=a_1+a_2-a_3$, which vanishes at every $z_i$, and truncates at weight $\rho D$. The result $\Phi_3$ has the same jets as $\Phi$ at every $z_i$ and is divisible by the $g_{3e}$.
\item \emph{Read off matrices}: put $J_0=\lfloor\rho T\rfloor$, $b'_e=\max(0,b_e-2J_0)$ and $h_\ell=\prod_eg_{\ell e}^{b'_e}$. The probe $S_\ell$ at label $i$ has a row for each monomial $t^I$ of bounded degree and a column for each $u^J$ with $|J|\le J_0$; the entry is the coefficient of $u^J$ in $h_\ell(z_i+u)(z_i+u)^I$. Its rows lie in the $\ell$th of three disjoint row blocks. It has rank $d=\binom{J_0+f}{f}$, because $h_\ell(z_i)\ne0$ makes multiplication by $h_\ell(z_i+u)$ invertible on truncated jets, and the number of rows is $O_k(T^f)$, polynomial in $T$, with $r/d$ bounded in terms of $k$. The passage from Witt to ordinary variables uses $(z_0+\xi_0)^P-(z_0+u)=\xi_0^P-u$ over $\F_p$; together with the energy bound it keeps the certificate degree at most $(s+4)TP$, independently of $k$.
\end{enumerate}

\paragraph{The saving.} At a prime of $A_\ell$ the entries of $S_\ell$ are divisible by $\prod_eG_{\ell e}^{v_e}$ with $v_e/T\ge\frac{e-1}2-3\epsilon e$, which sums to $\frac T2(\log ABC-R)$ up to $10\epsilon TH$. At infinity, clause (i) puts at least $(\frac12-\epsilon)$ of the degree in the variable of $a_1$, whose digit polynomial has degree $\approx k\log A/H$, so $T^{-1}\log\|S_1\|_\infty\le\frac12(H+\log A)+3\epsilon H$. Subtracting \cite[(4.7) and \S4.3]{OAI-ABC},
\[
 \frac1T\sum_vn_v\min_\ell\log\|S_\ell\|_v\le\tfrac12(R-H)+13\epsilon H+\tfrac12\log2\le-\tfrac\eta4H\qquad(H\text{ large}),
\]
which is \eqref{eq:saving}; we rechecked these constants. The bound does not identify the minimizing probe: at infinity it uses the probe of the smallest entry, and at a prime the probe of the entry that the prime divides, and the minimum can only be smaller.

\paragraph{The coupling.} For each large prime $p\equiv1\bmod4$, $K=\Q(i)$ has an unramified place of degree one above $p$ (residue field $\F_p$), and \cref{prop:aux}, applied to the points $(A_i,B_i)$, excludes at most $Z_{\rm bad}$ of the $N+Z_{\rm bad}$ triples of the sublist. There are finitely many $N$-element subsets, so one of them consists of targets for infinitely many such $p$ and for every multiple $T$ of $T_0$ \cite[\S4.5]{OAI-ABC}. For each such $p$ and each target $i_*$ of this fixed sublist, the coefficient pairing \cite[Lemma~4.2]{OAI-ABC} turns the common jets of $\Phi,\Phi_3$ into a $d\times r$ matrix $G$ of polynomials on $W_s^f$ over $\F_p$ with
\begin{equation}\label{eq:cert}
 G(S_{i,1}-S_{i,\ell})\equiv0\ \text{ at }z_i\ \ (\text{all }i,\ell),\qquad GS_{i_*,1}\equiv I_d\ \text{ at }z_{i_*},
\end{equation}
as Witt jets through weight $\rho TP$. The identity at the target comes from $\Phi(z_{i_*})=f_*(A_{i_*},B_{i_*})\neq0$; this is the nondegeneracy, the analogue of $W\ne0$.

\subsection{The finite obstruction}
\begin{theorem}[{Finite obstruction \cite[Thm.~2.1]{OAI-ABC}, abridged}]\label{thm:obstruction}
Fix $s,b_0\ge2$, $T_0\ge1$, $C_*\ge1$, $\rho>0$, $0<\zeta\le1$. For every sufficiently large $k$ and all bounds $F,A_0$ there are $N\ge2$, $H_{\min}>0$, $\Lambda>1$ such that the following cannot hold simultaneously: (i) a totally imaginary field $K$, heights $H_1\ge H_{\min}$, $H_{i+1}\ge\Lambda H_i$, and $z_i\in\Z^f$ ($f\le F$) with $\|z_i\|_\infty\le \exp(2H_i/k)$, $1\le i\le N$; (ii) for every large multiple $T$ of $T_0$, matrices $S_{i,\ell}\in\mathrm{Mat}_{r\times d}(\OO_K)$ of rank $d$ ($1\le\ell\le b_0$) in disjoint row blocks, with $r/d\le A_0$ and $r$ bounded by a polynomial in $T$, with $\log\max_\ell\|S_{i,\ell}\|_v\le3TH_i$ at infinity and $\sum_vn_v\min_\ell\log\|S_{i,\ell}\|_v\le-\zeta TH_i$; (iii) for arbitrarily large $p$, at an unramified degree-one place, for \emph{every} target $i_*$ a polynomial matrix $G$ of weighted degree $\le C_*TP$ satisfying \eqref{eq:cert} through weight $\rho TP$.
\end{theorem}

The content lies in the requirement that \emph{one} $G$ serves all labels. At a single label a constant $G$ built from left inverses of the probes in their disjoint row blocks satisfies \eqref{eq:cert} trivially \cite[\S2.2]{OAI-ABC}. With $N$ labels, a single polynomial matrix of degree $C_*TP$, with $C_*$ fixed before $k$ and hence before $N$, must kill all probe differences to order $\rho TP$ at $N$ points. That is an interpolation constraint, and the separated heights will make it incompatible with the saving.

\subsection{The final reduction}\label{subsec:final} With $b_0=3$, $C_*=s+4$, $\zeta=\eta/4$ the construction yields three conclusions, in this order.
\begin{enumerate}[label=(\arabic*)]
\item There is no list of $\mathcal M=(k+1)^{3E}(N+Z_{\rm bad})$ exceptional triples with $H_1\ge H_{\min}$ and $H_{i+1}\ge\Lambda H_i$ \cite[Prop.~4.1]{OAI-ABC}.
\item If the exceptional heights were unbounded, one could choose such a list one triple at a time. So they are bounded; there are finitely many exceptional triples, and $K_\varepsilon$ exists. This argument gives no value for $K_\varepsilon$. The explicit constant of \cite[Thm.~A]{OAI-ABC} comes from the Vojta route, which we do not discuss.
\item Separately, split the dyadic ranges $c\in[2^{2^j},2^{2^{j+1}})$ into residue classes modulo $L$, with $2^{L-1}\ge\Lambda$ and $2^{j_0}\log2\ge H_{\min}$. This gives Theorem~D of \cite{OAI-ABC}: at most $j_0+L(\mathcal M-1)\le\exp\exp\exp(10^{12}/\eta)$ ranges contain exceptional triples. The count is effective, but it gives no bound on the \emph{last} exceptional range, because a single distant exception never forms a separated list. Theorem~D is not needed for (2).
\end{enumerate}
\section{Why the finite obstruction holds}\label{sec:proof}

The proof of \cref{thm:obstruction} has two stages, separated by a definition in which every polynomial identity has become a statement about linear maps \cite[Def.~8.1]{OAI-ABC}. \Cref{fig:route} shows the route.

\paragraph{Notation.} We keep the paper's letters where possible. Labels $i\le N$ index the triples, with heights $h_i=TH_i$ satisfying $h_{i+1}\ge\Lambda h_i$. $B$ is a large integer, fixed before the digit parameter $k$, that sets the size of the masks of \cref{subsec:compile}. The $n$ ``channels'' come from \S5 of the paper, and
\[
 N=\lceil \exp(1000nB)\rceil,\qquad m_*=\lceil \exp(100nB)\rceil,\qquad \Lambda=1+64m_*/\zeta .
\]
The four points $A,L,M,T$ of \cref{fig:stack} have $w=W(\{A,L,M,T\})$, $s_A=|AT|$ and $\eg=w-s_A>0$, where $L,M$ sit at a small height $t$. Constants such as $c_0$, $C_{\rm dim}$, $\alpha_0$ depend only on the parameters fixed before $B$. The points $A,L,M,T$ are unrelated to the scale $T$, the triple $(A,B,C)$ and the list length $\mathcal M$; we keep the paper's letters.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,
 box/.style={rectangle,rounded corners=2pt,draw=ink!60,fill=ink!3,align=center,text width=3.25cm,minimum height=0.95cm,inner sep=2pt},
 atg/.style={box,draw=tealblue,fill=tealblue!7,text width=3.7cm},
 ari/.style={box,draw=rust,fill=rust!6},
 e/.style={-{Stealth[length=2mm]},draw=ink!75}]
 \node[ari] (tri) at (0,0) {exceptional triples\\ $R\le(1-\eta)H$, spaced heights};
 \node[ari] (aux) at (0,-1.45) {\cref{prop:aux}: one $f_*$, three directions\\ (Witt slots, energy)};
 \node[ari] (prb) at (0,-2.9) {probes $S_{i,\ell}$: saving \eqref{eq:saving};\\ certificate $G$ \eqref{eq:cert}};
 \node[box] (obs) at (4.3,-2.9) {\cref{thm:obstruction}\\ finite obstruction};
 \node[box] (cmp) at (4.3,-1.45) {\S\S5--8: polarization,\\ decoder, transport\\ $\Rightarrow$ linear-map data};
 \node[atg] (up) at (8.6,-0.4) {char.\ $0$: \cref{prop:menu}\\ $\HH(X_m)\le m\HH(U)+L_c$};
 \node[atg] (lo) at (8.6,-2.5) {char.\ $p$: \cref{prop:residue}\\ decoder test $+0.9\eg\log m$};
 \node[atg] (thm) at (8.6,-4.3) {\cref{thm:adelic}\\ adelic comparison \cite{OAI-ADL}};
 \node[box] (fin) at (4.3,-4.55) {no spaced list of length $\mathcal M$\\ $\Rightarrow$ finitely many exceptions\\ $\Rightarrow K_\varepsilon$; Theorem D};
 \draw[e] (tri)--(aux); \draw[e] (aux)--(prb); \draw[e] (prb)--node[above,font=\scriptsize]{(i)--(iii)}(obs);
 \draw[e] (obs)--node[right,font=\scriptsize]{proof}(cmp);
 \draw[e] (cmp.east)--(up.west); \draw[e] (cmp.east)--(lo.west);
 \draw[e] (thm)--(lo); \draw[e] (thm.north east) to[bend right=40] (up.south east);
 \draw[e,rust,thick] (up.south)--node[right,font=\scriptsize,text=rust]{contradiction}(lo.north);
 \draw[e] (obs)--(fin);
\end{tikzpicture}
\caption{The direct route. Rust: arithmetic specific to $abc$ \cite[\S\S3--4]{OAI-ABC}. Grey: the reduction to linear maps (\S\S2, 5--8 there). Teal: arithmetic tensor geometry (\S\S9--12 there).}\label{fig:route}
\end{figure}

\subsection{Compiling the certificate into linear maps}\label{subsec:compile}
The certificate $G$ lives in characteristic $p$ and depends on $p$ and on the target. The tensor argument needs integral matrices over $K$ fixed before $p$ (for \cref{thm:adelic}), linear maps over $\F_p$ (for \cref{prop:residue}), and bounds in which the number $N$ of labels is absent or beaten by other parameters. Sections~5--8 of \cite{OAI-ABC} produce exactly this, in three steps.

\emph{Polarization} (\S5 there). The encoded points are spread over $n$ signed sums (``channels''), using BCH sign matrices with controlled second and fourth moments. $G$ is extended to a polynomial $\mathcal TG$ whose degree in each channel is about $1/n$ of the total and whose jet identities hold in all directions at the new points. Existence rests on a simultaneous freeness statement, proved with a Koszul complex and a Lefschetz-type positivity estimate (Lemma~5.4 there). Every later cost is then per channel, so the growing tuple length and aspect ratio of the probes are harmless.

\emph{Packets and the decoder} (\S6). In each channel the encoded value is placed at the centre of the unitriangular group $\mathrm{UT}_{s+1}(W_s)$, on a quotient by a subgroup, and translated by a known \emph{mask}. A \emph{packet} is the span of low-order Taylor functionals at that point, and one fixed projection $\pi$ gives coordinates on every packet. Pairing packets with $\mathcal TG$ gives the \emph{decoder}. It kills all probe differences at all labels and returns $\pi^{\otimes n}(v)\otimes x$ on the target's first probe. This remains true when up to a fraction $\beta$ of the channels carry arbitrary vectors (robust decoding, Lemma~6.3).

\emph{Transport} (\S\S7--8). The packets at the label-dependent points are supplied from one common list of masks by rational Hermite interpolation matrices $R_{ij}$, fixed before $p$. Elementary moves in the group see only residues mod $p$, so they can be interpolated; central translations keep all $s$ Witt slots; commutators connect the two. The heights satisfy $\sum_jh(R_{ij})\le\frac14\zeta h_i$, because the moves encode digits of size $\exp(O(H_i/k))$; the digit parameter $k$ pays for this. The transport errors split into two parts. One is shared by all labels and vanishes on a common subspace of small codimension. The other is label-specific and of much smaller rank; summed over the $N$ labels it is beaten by taking $B$ large.

\subsection{The upper bound: a hidden position costs $O(1)$}\label{subsec:upper}
Place the data on the four points of \cref{fig:stack}. For label $i$, let $W_i$ be the tensor product of the transports $R_{ij}$ (columns at $L$, rows at $M$) with copies of the masks at $A$ and $T$; the probe has its column at $M$ and its row at $T$. Let $U_j$ be the \emph{stack at $M$} of the differences $W_i\otimes(S_{i,1}-S_{i,\ell})$ for $i\le j$. Then $\HH(U_j)$ is nondecreasing in $j$, by projection. Since one linear map at $M$ produces all the blocks, the sequence $\HH(U_j)$ is also confined to an interval of length $O(\eg nB+n)$ that \emph{does not depend on $N$} \cite[Lemma~11.1]{OAI-ABC}. This is where the \emph{selection principle} enters: if $\HH(U_1)\le\dots\le\HH(U_N)$ and $\HH(U_N)-\HH(U_1)\le\Gamma$, then some step satisfies $\HH(U_{i+1})-\HH(U_i)\le\Gamma/(N-1)$. With $N$ labels some step is therefore quiet:
\begin{equation}\label{eq:pigeon}
 \HH(U_{i_*})-\HH(U_{i_*-1})\le\Delta_0,\qquad m_*\Delta_0\le1 .
\end{equation}
The target $i_*$ is chosen at this step; a single triple would give nothing to average over. The paper locates the need for more than one triple precisely here: ``With just one triple the target is prescribed and there is no earlier tensor $U$ to compare it with'' \cite[\S13.2]{OAI-ABC}.

Put $U=U_{i_*-1}$ and $C=W_{i_*}\otimes S_{i_*,1}$. Let $X_m$ be the stack at $M$ of the $m$ tensors obtained by inserting $C$ in each position among $m-1$ copies of $U$; for instance $X_3$ has the blocks $C\otimes U\otimes U$, $U\otimes C\otimes U$, $U\otimes U\otimes C$. At each place $v$ write $S_{i_*,1}=S_{i_*,a}+(S_{i_*,1}-S_{i_*,a})$, with $S_{i_*,a}$ a probe of smallest norm at $v$. This splits $X_m=E_v+Y_v$.
\emph{The difference part} $Y_v$ is one tensor restriction, at $M$, of $(U_{i_*})^{\otimes m}$. Hence $\HH(Y_v)\le m\HH(U)+m\Delta_0\le m\HH(U)+1$. \emph{The minimal part} $E_v$ carries the saving. The weighted sum of its log norms is at most
\[
 \underbrace{-\zeta h}_{\text{saving}}+\underbrace{\tfrac14\zeta h}_{\text{transports}}+\underbrace{\tfrac18\zeta h}_{\text{$m-1$ copies of }U}+\underbrace{\tfrac18\zeta h}_{\text{entry count}}=-\tfrac12\zeta h ,\qquad h=h_{i_*}.
\]
The third term is where the \emph{separation of heights} enters: $h_{i+1}\ge\Lambda h_i$ with $\Lambda=1+64m_*/\zeta$ makes all earlier labels negligible against the target's saving, even when they are repeated $m_*$ times.
\Cref{prop:menu} now gives, for all $m\le m_*$,
\begin{equation}\label{eq:upper}
 \HH(X_m)\le m\HH(U)+L_c,\qquad L_c=1+w\log\frac{3}{2^{\alpha_0}-1},
\end{equation}
with $L_c$ independent of $m$ \cite[Prop.~11.2]{OAI-ABC}. What is uniform is the excess $\HH(X_m)-m\HH(U)$, not $\HH(X_m)$ itself: recording the position of $C$ among $m$ factors costs at most $L_c$. Applying \eqref{eq:soft} to the $m$ positions separately would instead add $w\log m$, enough to cancel the entire gain of the lower bound. In short, \emph{the arithmetic saving, placewise choice and the quiet step together make the position of the target cost $O(1)$}.

\subsection{The lower bound: testing the position}\label{subsec:lower}
Now pass to characteristic $p$ via \cref{prop:residue}, with $m=m_*$ fixed. Add an $m$-wire from $A$ to $T$ carrying a test index $j$. Apply the decoder at $T$ to factor $j$, with the input packets supplied at $A$. Consider first the \emph{ideal} tensor, in which transport errors are ignored; the actual tensor is compared with it below. If $C$ sits at a position other than $j$, the decoder kills the tested factor, which is a difference in $U$. If $C$ sits at position $j$, the decoder returns the projected packet coordinates and the probe input. So in the ideal tensor the position of $C$ equals the index $j$ carried at $A$ and $T$, and it is already recorded at $M$. Copying it to $L$ costs at most $(\eg/10)\log m$, by a copying lemma valid for local functionals \cite[Lemma~10.2]{OAI-ABC}. Now the blocks are disjoint at \emph{every} point: the stack has become a direct sum, worth $w\log m$. The test itself cost only the wire, $s_A\log m$. The net gain is
\[
 (w-s_A-\tfrac{\eg}{10})\log m=0.9\,\eg\log m\ \ge\ 90\,\eg nB .
\]
Raising $L,M$ to the small height $t$, which is needed to damp the vertical errors below, costs at most $5\eg nB$ (\cref{tab:ledger}); this leaves $85\eg nB$.

Two kinds of error must be controlled. \emph{Transport errors} are estimated through two matrix ranks of one error tensor. The horizontal rank $r_h$ sees the split discrepancies and the shared kernel. The vertical rank $r_v$ sees only the masks; it depends on $N$, but it is damped by the small height $t$. Joint convexity combines them into $\HH_p\le|LM|\log r_h+t\log r_v+o(1)$ \cite[Cor.~10.3, Lemma~12.1]{OAI-ABC}. \emph{Mismatches} are grouped. For a fixed test position, all mismatched words form a single product with $X_{m-1}$, so there are $2m$ error terms rather than $m^2$. This is why \eqref{eq:upper} is needed at both $m_*$ and $m_*-1$.
The outcome \cite[\S12]{OAI-ABC} is
\[
 85\,\eg nB\ \le\ L_c+n\bigl(|MT|+s_A\log C_{\rm dim}\bigr)+(2w+\eg)\log2+o(1)\qquad(p\to\infty).
\]
Divide by $n$ and let $p\to\infty$. All the remaining constants were fixed before $B$, so the inequality fails for large $B$, and \cref{thm:obstruction} follows.

\subsection{The ledger}\label{subsec:ledger}
\Cref{tab:ledger} collects the terms. The local saving does not appear in the final inequality. Its only job is to make the excess $\HH(X_m)-m\HH(U)$ in \eqref{eq:upper} bounded independently of $m$.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}lXl@{}}
\toprule
term & meaning & size\\
\midrule
\multicolumn{3}{@{}l}{\emph{Characteristic $0$: upper bound \eqref{eq:upper}}}\\
saving & best probe at each place (divisibility; smallest entry at $\infty$) & $-\zeta h$\\
transport heights & $R_{ij}$ fixed before $p$; paid by $k$ & $+\zeta h/4$\\
earlier labels & $m-1$ copies of $U$; paid by the separation $\Lambda$ & $+\zeta h/8$\\
entry count & Euclidean vs maximum norm at $\infty$ & $+\zeta h/8$\\
placewise choice & loss in \cref{prop:menu} & $w\log\frac3{2^{\alpha_0}-1}$\\
quiet step & $m$ times the increment \eqref{eq:pigeon}; paid by $N\gg m_*$ & $\le1$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Characteristic $p$: lower bound}}\\
position gain & stack $\to$ direct sum on $\{A,L,M,T\}$ & $+w\log m$\\
test cost & wire $A\to T$ & $-s_A\log m$\\
copy cost & position copied from $M$ to $L$ & $-(\eg/10)\log m$\\
mask tilt & raising $L,M$ to height $t$ & $-5\eg nB$\\
errors & two ranks of one tensor; $2m$ grouped terms & absorbed ($100\eg\le c_0$)\\
\bottomrule
\end{tabularx}
\caption{Gains and costs in the proof of \cref{thm:obstruction}, following \cite[\S\S11--12]{OAI-ABC}. The first four rows sum to $-\frac12\zeta h$. With $\log m_*\ge100nB$ the lower bound exceeds the upper bound by at least $85\eg nB-O(n)$.}\label{tab:ledger}
\end{table}
\section{Comparison with the ERH proof}\label{sec:comparison}

\subsection{Shared, analogous, specific}
\Cref{tab:compare} places the two proofs side by side, and \cref{fig:concept} separates what they share. We distinguish three kinds of sharing, then analogies, then what is specific.

\emph{The same theorem, used as a black box.} Both papers use the adelic comparison theorem \cite[Thm.~A.1]{OAI-ADL}. The ERH paper upgrades it to one functional over $\overline\Q$, with suprema at the finite places and without the archimedean functionals \cite[Thm.~4.2]{OAI-ERH}. The abc paper uses it over one field $K=\Q(i)$, with expectations, and keeps the archimedean $P_v$, which it needs for \cref{prop:menu}. The comparison theorem is not special to these two problems: at least four other manuscripts of the same release cite its Theorem~A.1 (on Vojta's conjecture, the $p$-adic Schanuel conjecture, relations among periods, and Zilber--Pink).

\emph{The same statement, proved in each paper.} Joint convexity of the placement is \cite[Prop.~10.1]{OAI-ABC} and \cite[Lemma~4.4]{OAI-ERH}. Each paper proves it from \cite[Lemma~3.2, Prop.~3.3]{OAI-EUC}.

\emph{The same code.} In Lean the sharing is literal, and it can be measured at two levels. \emph{Imports:} $243$ of the $507$ modules in the import closure of the abc solution also lie in the closure of the ERH solution, namely $45$ modules of the ERH \texttt{Price} library and $198$ modules under \texttt{Transcendence} (tensor, arithmetic and general utilities, not all of them specific to ATG). \emph{Declarations:} following the constants that the three abc theorems actually use, $306$ declarations of the ERH tree are reached, in $38$ of the $45$ \texttt{Price} modules. They include the geometric functional, the local product formula, the height obstruction behind \cref{thm:adelic}, and joint convexity (\cref{sec:formalization}).

\emph{Analogous only} (different theorems in the same role). The passage to a residue field is exact and one-sided in ERH, and an approximation on a fixed list in abc (\cref{prop:residue}). Copying an index to a new point costs at most the width increment in \cite[Lemma~6.1]{OAI-ERH}, for geometric functionals, and at most twice the increment in \cite[Lemma~10.2]{OAI-ABC}, which is valid for local functionals. In both proofs the gain is a difference of mean widths times the logarithm of an alphabet: in ERH a copy outside a convex set reveals digits, in abc a position shared on $\{A,L,M,T\}$ beats the chord $AT$.

\emph{Specific to abc:} everything in \cref{sec:jets} (Witt jets, the energy grading, three directions, digit encodings); the compilation of \cref{subsec:compile}; placewise choice; stacks and the pigeonhole on increments; the separation of heights; the decoder test and the grouping of errors. \emph{Specific to ERH:} Dwork's congruences and tags; pressure and the activation inequality; the CAT(0) unfolding of \cite[Lemma~16.8]{OAI-ERH}; and the angular budget that produces the exponent $\frac12$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,
 core/.style={rectangle,rounded corners=3pt,draw=tealblue,fill=tealblue!7,align=center,text width=8.6cm,inner sep=4pt},
 app/.style={rectangle,rounded corners=3pt,draw=ink!60,fill=ink!3,align=left,text width=5.4cm,inner sep=4pt},
 e/.style={-{Stealth[length=2mm]},draw=ink!70}]
 \node[core] (core) at (0,0) {\textbf{shared layer}\\[1pt]
 adelic comparison theorem \eqref{eq:pf} \cite[Thm.~A.1]{OAI-ADL}, used as a black box\\
 rules: $\otimes$, restriction, $\operatorname{soft}_{W(S)}$, wires; joint convexity (proved in each paper)\\
 Lean: shared \texttt{Price} modules};
 \node[app,anchor=north east] (erh) at ($(core.south)+(-0.25,-0.8)$) {\textbf{ERH} \cite{OAI-ERH}\\
 input: prime excess from a zero,\\ \quad recorded by Dwork tags\\
 object: label tensor $T\subset T^+$\\
 bridge to $\F_q$: exact $J\le\HH$\\
 nondegeneracy: \emph{unconditional} construction\\
 contradiction: $c_0A\le o(1)$};
 \node[app,anchor=north west] (abc) at ($(core.south)+(0.25,-0.8)$) {\textbf{abc} \cite{OAI-ABC}\\
 input: placewise saving of the probes\\
 object: stack $X_m$ on four points\\
 bridge to $\F_p$: two-sided $\HH_p\approx\HH$\\
 nondegeneracy: \emph{conditional}, decoder\\ \quad built from the triples\\
 contradiction: $85\eg nB\le O(n)$};
 \draw[e] ($(core.south)+(-1.2,0)$) -- (erh.north);
 \draw[e] ($(core.south)+(1.2,0)$) -- (abc.north);
\end{tikzpicture}
\caption{What is shared and what is problem-specific. The upper box is common to the two proofs; the lower boxes have the same \emph{shape} (local input, auxiliary tensor, bridge to a residue field, nondegeneracy, contradiction) but different content.}\label{fig:concept}
\end{figure}

\begin{table}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
 & ERH \cite{OAI-ERH,EtoERH} & $abc$ (direct proof) \cite{OAI-ABC}\\
\midrule
hypothesis & a zero off the critical line & a long spaced list of exceptional triples\\
local input & a persistent excess of primes, recorded through Dwork's congruences as tags at each prime & three probes with a placewise saving \eqref{eq:saving}\\
addition and multiplication & Frobenius powers ($b^m\equiv b$) and digit arithmetic at an auxiliary prime & divisibility by $G^e$ (energy grading); $a+b=c$ as a congruence of jets\\
auxiliary object & label tensor with tags & stack $X_m$ of transported probes on four points\\
global cost & archimedean size and entropy; budget $m^2\ll X$ & transport heights ($k$), earlier labels ($\Lambda$), quiet step ($N\gg m_*$)\\
nondegeneracy & a separate, unconditional geometric lower bound & the decoder identity at the target, built from the triples\\
contradiction & $c_0A\le o(1)$ & $85\eg nB\le O(n)$\\
\bottomrule
\end{tabularx}
\caption{The two proofs in the same coordinates.}\label{tab:compare}
\end{table}

\subsection{Divisibility, amplification, cost control}\label{subsec:dac}
In \cite{Eto2026v1,EtoERH} we read the earlier proofs through three inequalities \cite[\S9]{EtoERH}: (PF) the product formula bounds the local savings of one auxiliary object by its size; (Div) divisibility gives a saving proportional to a multiplicity $m$; (Ht) the size grows linearly in $m$. \emph{Amplification} lets $m$ grow until (Div) beats (Ht), contradicting (PF); \emph{cost control} keeps every other term below that gain.
We did not assume that the scheme applies here. It applies only in part.

\emph{Divisibility and height fit the arithmetic half.} \eqref{eq:saving} is precisely ``Div exceeds Ht'', with excess about $\frac12(H-R)$ per unit of $T$. The factor $\frac12$ is structural, since both sides are halved. The scale $T$ multiplies gain and cost alike, so it is not an amplification.

\emph{(PF) is not applied to any one probe.} The replacement for (PF) is \cref{prop:menu}, a product inequality for a tensor decomposed differently at each place. It rests on a height estimate for a single tensor, which is where the product formula does enter.

\emph{Amplification is informational.} What grows is not a multiplicity but the number $m$ of positions of the target among tensor factors, and the gain is $\eg\log m$, not linear in $m$. The quantity that must not grow is the excess $\HH(X_m)-m\HH(U)$ in \eqref{eq:upper}, which the saving keeps bounded independently of $m$. A logarithmic gain of this kind is not new: the reveal bound of the ERH construction has the same form.

\emph{Cost control takes new forms.} The inequality $m_*\Delta_0\le1$ has the shape ``multiplicity times remainder $\le$ budget''. But the remainder is made small by averaging over $N\gg m_*$ labels, not by an arithmetic excess. Separately, $k$ pays for the transport heights, $\Lambda$ for the earlier labels, and $B$ for leakage.

\emph{Mechanisms outside the scheme.} In our reading four mechanisms have no counterpart in the scheme. The first and last are also new relative to the ERH proof; the middle two have analogues there.
\begin{enumerate}[label=(\alph*)]
\item \emph{Selection.} A monotone potential $j\mapsto\HH(U_j)$ whose total increase $\Gamma$ does not depend on $N$ has a step of size at most $\Gamma/(N-1)$; the target is chosen there. This elementary increment argument is the reason the direct proof needs many triples rather than one.
\item \emph{Detection.} Here the position recorded at one point (in the stack $X_m$) costs only $O(1)$ above $m\HH(U)$, by \eqref{eq:upper}. A test that makes it shared raises the value by its mean width while costing only a chord; the nondegeneracy of the target is what makes the hidden index readable. ERH reveals information by copying in a similar way, but there the revealed information is a fixed digit, not a position chosen by the proof.
\item \emph{Change of characteristic with rank-measured errors.} Identities that exist only modulo $p$ are transported by matrices fixed before $p$, with errors controlled by rank and corrected by robust decoding. ERH also passes to a residue field, at one fixed auxiliary prime, without transport or decoding.
\item \emph{Coupling by jets.} Addition enters only as a congruence of Witt jets at finitely many points, multiplication as divisibility in the base slots, and one polynomial serves three directions.
\end{enumerate}
We do not claim that these four exhaust what is new, nor that they are independent of each other. We leave open whether the scheme should be revised for ERH as well.

\subsection{An answer to the central question}\label{subsec:answer}
Why can the same tensor geometry control the primes and the interplay of addition with multiplication? In our reading of these two proofs, because the shared layer contains no arithmetic of either problem. In both it acts as a \emph{ledger}: a functional that is additive under $\otimes$, monotone under local maps, linked across all places by \eqref{eq:pf}, and pricing shared information by mean width. A problem enters through two inputs: (1) a profile of local arithmetic savings, and (2) an algebraic or geometric certificate that some tensor is nondegenerate.

In ERH the savings come from the hypothetical zero, through the excess of primes that Dwork's congruences record, and the certificate comes from a separate, unconditional geometric construction. In abc both are built from the hypothetical triples, in four stages: multiplicative structure produces the local divisibility savings (divisibility by $G^e$); the additive relation couples the different probes through a congruence of jets; the nonvanishing of the auxiliary polynomial at the target, $\Phi(z_{i_*})\ne0$, makes the coupling nondegenerate; and the decoder uses that nondegeneracy to detect the position of the target.
Neither \cref{thm:adelic} nor the general rules of the calculus refer to the problem being solved. This is an interpretation of the role of ATG in the two proofs we analyzed, not a theorem and not a characterization of ATG in general. It is supported by the black-box use of \cref{thm:adelic} in both papers and by the shared Lean library.
\section{Formalization and independent verification}\label{sec:formalization}

Three questions must be kept apart: whether the Lean proof is accepted by a kernel; whether the formal statements say what the conjecture says; and whether the Lean proof follows the paper. We answer the first two on our own machine, and the third only in part.

\subsection{The formal statements}
The challenge file \texttt{ComparatorChallenges/ClassicalABC.lean} \cite{OAI-LEAN} defines $\texttt{radical}\ n$ as the product of the prime factors of $n$ and states three theorems: finiteness of the set of coprime positive triples $a+b=c$ with $\operatorname{rad}(abc)^{1+\varepsilon}<c$; existence of $K$ with $c<K\operatorname{rad}(abc)^{1+\varepsilon}$; and finiteness of the triples of quality $>1+\varepsilon$. Coprimality is written as pairwise coprimality of the \emph{set} $\{a,b,c\}$, which is equivalent to $\gcd(a,b)=1$ for $a+b=c$; the set collapses only for $(1,1,2)$. The definitions and statements in the solution are textually identical to those in the challenge. The solution proves the constant form first, from \texttt{Rational.reduction finite\_obstruction}, and derives the two finiteness forms from it by the $\varepsilon/2$ argument of \cref{sec:abc}. We checked these deductions by hand and also formally: from the solution theorems we proved, in a separate file, the textbook form ($\gcd(a,b)=1$, $c=a+b$, non-strict inequality), computed \texttt{radical} on small inputs, and showed that Reyssat's triple lies in the exceptional set for $\varepsilon=\frac12$, so that the finiteness statement is not vacuous.

\subsection{The direct route in Lean}
The solution module is \leanb{OAI.NumberTheory.ABC.Main}; its import closure has $507$ files ($104{,}499$ lines). It contains no module of the effective development (\texttt{ABC/Effective}), of the curve or moving-divisor sections, or of the Vojta developments, so the formal proof of classical $abc$ does not pass through the Vojta route. We established this from the transitive import graph, computed twice independently, not from module names. The top of the proof follows the direct route of the paper: \texttt{FiniteObstruction} is an explicit-constant form of \cref{thm:obstruction}, with weaker hypotheses (any number field, no rank condition); \texttt{Rational.Forbidden} is \cite[Prop.~4.1]{OAI-ABC} with the same list length; and the step ``unbounded exceptional heights give a long spaced list'' is a greedy choice of an infinite spaced sequence. Lean applies the obstruction over $\Q$, adjoining $i$ only inside the construction of the tensor functional, whereas the paper works over $\Q(i)$. Theorem~D is not formalized and is not needed. Some constants differ from the paper ($\eta/100$ for $\eta/1000$), and some steps are formalized in specialized or one-sided form \cite[Props.~8.2, 9.4]{OAI-ABC}. Sections~11--12 of \cite{OAI-ABC} are packaged as a single statement about one target (\texttt{PriceJump}), whose documentation refers to a lemma of the effective companion paper; that lemma's statement is proved in the classical closure itself. Conversely, the closure of the effective solution contains $491$ of the $507$ modules of the classical one: the routes share their machinery, and only the classical route is self-contained without the Vojta files. We compared paper and code at the level of interfaces, not proof by proof.

\emph{Sharing with ERH.} The counts in \cref{sec:comparison} come from the transitive import graph and from a declaration-level dependency extraction run in the elaborated environment, following all constants in the types and values of the three theorems. Among the shared declarations are \texttt{ColdPrice} (the geometric functional) and \texttt{ProductFormulaAt} (the local product formula). The packaging differs: ERH builds one functional over $\overline\Q$, abc one per number field.

\subsection{Independent compilation and kernel checks}
All runs below were performed by us on an Apple M5 laptop (24\,GB), with the sources at commit \texttt{0a7d702} copied unchanged into a separate workspace (SHA-256 identical to the official files) and Mathlib at the pinned revision.
\begin{itemize}
\item \emph{Build.} \texttt{lake build} of the solution and challenge modules: success, all $507$ OAI modules compiled on our machine (410\,s). The only warnings are the three \texttt{sorry}s of the challenge file.
\item \emph{Axioms.} \texttt{\#print axioms} for the three theorems and seven key internal theorems: each depends on exactly \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}. An environment-wide scan finds no axiom outside Lean's core and no \texttt{implemented\_by} or \texttt{extern} in OAI code; a source scan finds no \texttt{sorry} or \texttt{native\_decide}. The two \texttt{opaque} definitions carry checked witnesses and add no axiom.
\item \emph{Kernel replay.} \texttt{leanchecker -{}-fresh OAI.NumberTheory.ABC.Main} (Lean's bundled tool, toolchain v4.34.1) replays every constant of the environment, including Mathlib, into an empty kernel environment: exit code $0$, no error output (362\,s). It uses the same C++ kernel as Lean.
\item \emph{Independent kernel.} lean4lean \cite{lean4lean}, a separate implementation of the Lean type checker written in Lean (commit \texttt{0048ed7}, built with v4.34.1), run with \texttt{-{}-fresh} on the same module: ``checked 512042 declarations'', exit code $0$, no errors (464\,s).
\item \emph{Comparator.} Comparator \cite{Comparator} (v4.34.0, with lean4export v4.34.0, both built with v4.34.1) checks that the theorems named in the official configuration have, in the solution, exactly the statements of the challenge file, use only the permitted axioms (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.choice}), and are accepted by the kernel on replay of the export. We ran it in a second, fresh copy of the workspace, so that it compiled the solution itself ($507$ OAI modules), as its documentation assumes. Result: ``Lean default kernel accepts the solution'', ``Your solution is okay!'', exit code $0$ (431\,s). Deviation: Comparator's sandbox \texttt{landrun} exists only on Linux; on macOS we used the unsandboxed shim shipped with Comparator, so there is no protection against a malicious solution interfering with the checker.
\end{itemize}
These checks establish that the three formal theorems, as stated in the challenge file, are proved from the standard axioms and accepted both by Lean's kernel and by the independent kernel lean4lean. They do not establish that the Lean proof follows the paper, which we checked only at the level described above. A third-party report \cite{Sutherland-ABC} describes similar checks with further kernels on a sandboxed Linux machine; we have not used its results in place of ours.
\section{Concluding remarks}\label{sec:conclusion}

In our reading the direct OpenAI proof keeps the three ingredients of the Mason--Stothers argument, halved and distributed over different objects: probes carry the multiplicity, a Witt-coordinate certificate is the single auxiliary object, and a placewise product inequality replaces the product formula. The final contradiction is informational: a position whose recording costs $O(1)$ in characteristic zero can be detected at a profit of order $\log m$ in characteristic $p$. A small example (\cref{ex:three}) shows concretely how Witt coordinates get past the one-third barrier that blocks ordinary polynomials.

Three points deserve further study. \emph{The role of characteristic $p$}: the certificate exists only modulo large primes, and we do not know whether the obstruction could be run with a characteristic-zero analogue. \emph{Effectivity}: in the direct proof many triples are needed for the choice of the target, and the effective route of \cite{OAI-ABC,OAI-VOJTA} proceeds differently there; we have not studied it. \emph{The scope of the ``ledger'' reading}: the ERH and abc proofs share the comparison theorem and its calculus, and at least four other manuscripts of the same release cite that theorem; whether these uses fit the same pattern (a saving profile plus a nondegeneracy certificate) is a question, not a claim.
\section{Use of AI tools}\label{sec:ai}
The reading of the papers and of the Lean development, the numerical checks, the verification runs of \cref{sec:formalization} and the drafting of this paper were carried out with AI tools: Anthropic's Claude (Opus 5.5) in Claude Code, with review by Codex (OpenAI). The human author directed the work and chose its scope and presentation. Any remaining errors are the author's responsibility, and corrections are welcome.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\providecommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}